\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.13in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}

\newcommand{\cL}{\mathcal L}

\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\Tor}{Tor}

\DeclareMathOperator{\diag}{diag}

\begin{document}
\title[Independent sums and convex progressions]{Polynomial Freiman--Ruzsa Bounds for Sums of Independent Small-Doubling Sets}
\date{Preprint, 28 December 2026}
\begin{abstract}
Let \(A\) have doubling \(K\) and be the injective image of a
Cartesian product under a map preserving pair sums. If every
factor has doubling at most \(\kappa\), then
\((2K)^{O_\kappa(1)}\) translates of one convex coset progression
of rank \(O_\kappa(\log(2K))\) cover \(A\). Evaluation on the
doubled body is injective and uses at most \(|A|\) parameters.
The number of factors is arbitrary. In particular the result
holds for all proper generalized arithmetic progressions.
We prove a weighted version using the collision probability of the
evaluated sum and its overlap with the target. Four random
differences per factor control the contribution of sites outside
the chosen lattice coordinates. For interval factors we also
characterize collision growth by a minimum over integer relations.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{Introduction}

The binary map \((x_i)\mapsto\sum_{i=0}^{m-1}2^i x_i\) takes
\(\{0,1\}^m\) bijectively onto an interval. There are \(3^m\)
possible coordinate sums and only \(2^{m+1}-1\) sums in the
image. We ask how far this reduction in doubling forces a
corresponding reduction in the dimension of a covering progression.
The coordinates may themselves be arbitrary sets of bounded doubling.

Write \(P=H+\phi(C\cap M)\), where \(M\) is a Euclidean lattice of rank \(r\), \(C\) is a symmetric compact convex body in its span, \(H\) is a finite subgroup of an abelian group and \(\phi\) is a homomorphism. Write \(P[t]\) for the same presentation with body \(tC\). Its parameter count is \(|H||tC\cap M|\). We call \(P\) \(t\)-proper if evaluation on these parameters is injective. All logarithms are natural.
\begin{theorem}\label{product}
Let \(B_i\) be finite nonempty subsets of abelian groups with
\(|B_i+B_i|\le\kappa |B_i|\), \(1\le i\le m\). Let
\(G\) be abelian and \(f:\prod_i B_i\to G\) be injective with
\[
 x+y=z+w\quad\Longrightarrow\quad f(x)+f(y)=f(z)+f(w).
\]
Suppose \(A\subseteq f(\prod_i B_i)\) has size \(n>0\),
\(|A+A|=Kn\), and \(\prod_i|B_i|\le Mn\). Then at most
\((2KM)^{O_\kappa(1)}\) translates of one \(2\)-proper symmetric
convex coset progression cover \(A\). Its rank is
\(O_\kappa(\log(2KM))\) and its doubled parameter count is at most
\(n\). All bounds are uniform in \(m\).
\end{theorem}

Each interval has doubling less than two. Taking \(f\) to be
the evaluation of an integer box gives the following consequence,
for which Sections 2--6 also give an independent proof.
\begin{cor}\label{proper}
Let \(A\) have size \(n>0\) and \(|A+A|=Kn\). Suppose a translate of a proper generalized arithmetic progression of size at most \(Mn\) contains \(A\). Then at most \((2KM)^{O(1)}\) translates of one \(2\)-proper convex coset progression cover \(A\). Its rank is \(O(\log(2KM))\) and its doubled parameter count is at most \(n\).
\end{cor}
Here proper means that evaluation is injective on the original integer box. In particular one may take \(M=1\) for the entire progression. The group may have torsion. We omit any singleton digit intervals. An empty list of digits is allowed, giving the constant zero sum.

The distinction between boxes and convex bodies matters even in the integers \cite{LR,Manners}. The general estimate in \cite[Theorem 1.4]{Rag} has logarithmic cost \(O(\log(3K)\log\log(3K))\). Our hypothesis specifies a class for which the second logarithm can be removed. Inverse Littlewood--Offord results such as \cite[Theorem 2.1]{NV} typically start from concentration at an atom and describe many coefficients. Our invariant concerns the distribution of the whole sum.

Fix a base point in the product. Changing one coordinate changes
\(f\) by the same amount at every choice of the other coordinates,
by the pair identity on a rectangle. Consequently the image of
the uniform product law is a translated convolution of the
one-coordinate image laws. For the image probability \(p\),
injectivity gives \(\|p\|_2^2=1/\prod_i|B_i|\), while
\(p(A)\ge n/\prod_i|B_i|\ge1/M\) follows just by counting
one preimage per site.

Theorem~\ref{blocks} below allows unequal weights and collisions
even among the original sites. Its proof in
Sections~\ref{sec:blocks} and~\ref{sec:window} uses the simultaneous
lifting theorem of \cite{Internal} on each factor. Multiplying
the retained fractions of the separate lifts could lose an
exponential in \(m\). We instead choose a common set of
frequencies and control the discarded points by random differences.
The cost is governed by the total logarithmic Fourier loss.

We first treat intervals directly. Here the lift also identifies
the integer relations responsible for the collision probability.
Let \(U_i\) be independent and uniform on \(\{0,\ldots,q_i-1\}\), with \(q_i\ge2\). Set
\[
 Y=\sum_i U_iw_i,\quad R=\ker(\Z^m\to G,\ e_i\mapsto w_i),\quad
 Q=\diag(q_i),\quad N=\det Q .
\]
For \(p=\cL(Y)\), put \(c=\|p\|_2^2,\ u=\|p*p\|_2^2,\ D=\log(2c/u)\).
Write \(H_2(Y)=-\log c\) and use primes for independent copies. For \(R'\le R\) put \(r'=m-\rk R'\) and \(V'=N\det(Q^{-1}R')\), taking determinants in the actual spans and using determinant one in dimension zero.
\begin{theorem}\label{digit}
With absolute comparison constants,
\[
 D\asymp 1+\min_{R'\le R}\{r'+\log_+(cV')\}
 \asymp 1+H(Y+Y')-H_2(Y).
\]
Here \(\log_+ x=\max(0,\log x)\). For \(0<\epsilon\le1/2\), a translate of a convex coset progression of rank \(O(D)\) and doubled parameter count at most \(c^{-1}\exp O(D+\log(1/\epsilon))\) carries mass at least \(1-\epsilon\).
\end{theorem}

The factor \(c^{-1}\) is essential. For a uniform interval of arbitrary length \(D=O(1)\). A fixed power larger than one on \(c^{-1}\) would lose the conclusion of Corollary~\ref{proper} even in this example.

\section{A lattice estimate for the lifted spectrum}
For a lattice \(L\) write \(L^*\) for the dual in its span and \(\rho_s(L)=\sum_{x\in L}e^{-\pi\|x\|^2/s^2}\). We use the heat trace estimate of Letwin, Reis and Rothvoss \cite[Section 4, final proof]{LRR}, with \(s=1\) and \(C=(1-e^{-1/(2e)})^{-1}\). If every sublattice of \(L\) has determinant at least one, then \(\rho_1(L)\le C^{\rk L}\) for an absolute \(C\).

\begin{lemma}\label{min}
If \(P\) has minimum determinant among all sublattices of \(F\), including zero, then \(\rho_1(F)\le C^{\rk F}/\det P\).
\end{lemma}
\begin{proof}
A minimum exists by discreteness of each exterior lattice. The minimizer is primitive, since saturation decreases determinant by the index. Every sublattice of the orthogonal quotient \(F/P\) has determinant at least one, by lifting. The same holds for \(P^*\), since the determinant of a primitive sublattice of \(P^*\) equals that of its annihilator in \(P\) divided by \(\det P\). These identities follow by extending a primitive basis and taking orthogonal block determinants. By Poisson summation a translated Gaussian sum is maximal at zero. Sum along cosets of \(P\) and apply Poisson summation again to get
\(\rho_1(F)\le\rho_1(F/P)\rho_1(P^*)/\det P\).
\end{proof}

Let \(M\) be full and \(L\le M\). Put \(U=(\operatorname{span} L)^\perp\). The lifts of the annihilator of \(L\) in the torus of periods \(M^*\) form \(U\oplus L^*\). Normalize Lebesgue measure times counting measure by dividing by \(V=\det(M^*)\det L\), and denote the result by \(\nu\). This gives mass one to a period domain. Indeed for \(S=M\cap\operatorname{span}L\) the projection of \(M^*\) is \(S^*\), by primitivity. There are \([S:L]\) sheets and the period kernel in \(U\) has determinant \(\det(M^*)\det S\). In primal coordinates, with \(\Pi_U\) orthogonal projection,
\begin{equation}\tag{1}\label{vol}
 \frac{|\Tor(M/L)|}{\det(\Pi_U M)}
 =\frac{[S:L]\det S}{\det M}=V .
\end{equation}

\begin{prop}\label{lift}
Suppose a compact subset \(B\subset U\oplus L^*\) has squared radius at most \(b\ge1\), with \(\nu(B)\ge w e^{-b}\) and \(\nu(B+B)\le w e^b\) for \(w>0\). There exists \(L'\le L\) of ambient codimension \(O(b)\) with \(\det(M^*)\det L'\le w^{-1}e^{O(b)}\).
\end{prop}
\begin{proof}
Divide the measure by \(we^b\). Write \(a\ge e^{-2b}\) for the resulting mass of \(B\). Dilation by two gives \(2^{\dim U}a\le1\). If the maximal slice mass is \(v\), translating this slice by one point per occupied label gives at most \(1/v\) labels. Those of mass at least \(av/2\) form a set \(J\) of size at least \(a/(2v)\). Every slice over \(J+J\) in the sum has mass at least \(av/2\), so \(|J+J|\le4|J|/a^2\).

Apply weak Freiman dimension \cite[Corollary 1.12]{GMT} with \cite{GGMT} in a lattice basis. There is \(J_0\subset J\) of size \(e^{-O(b)}|J|\) or larger with difference span \(W\) of dimension \(O(b)\). Each raw slice has volume at most \(e^{\pi b}\) by Gaussian integration. Hence \(wV\le e^{O(b)}|J_0|\). Subtracting a member of \(J_0\) gives points in \(F=L^*\cap W\) of norm at most \(2\sqrt b\). Lemma~\ref{min} gives \(|J_0|\det P\le e^{O(b)}\). Since \(P\) is primitive in \(L^*\), projection of \(L\) onto its span is \(P^*\). Thus \(L'=L\cap P^\perp\) has determinant \(\det L\det P\) and codimension \(\dim U+\rk P\).
\end{proof}

\begin{cor}\label{slicer}
Under the hypotheses of Proposition~\ref{lift}, a compact part
of \(B\) of measure at least \(e^{-O(b)}\nu(B)\) lies in a
translate of \(U\oplus W\), where \(W\) is spanned by elements
of \(L^*\) and \(\dim U+\dim W=O(b)\). The conclusion holds
with any constant multiple of \(\nu\), scaling \(w\) accordingly.
\end{cor}
\begin{proof}
Keep the slices labelled by \(J_0\) in the proof. In its rescaled
measure they contribute at least
\(|J_0|av/2\ge e^{-O(b)}a^2/4\). Take the same difference
span \(W\), before taking the minimum determinant sublattice.
\end{proof}

\section{A simultaneous lift for digit laws}

The relative entropy of Haar measure conditioned on a subset of mass \(a\) is \(\log(1/a)\). Here \(a\) can be of order \(c\), exponentially small even when \(D\) is bounded. The next estimate separates these quantities. It uses a translated copy of each digit kernel to control its zeros. For entropy methods in large-spectrum problems see \cite{Lee}.

\subsection{The large spectrum}

In this section write \(G\) for the annihilator of \(R\) in \(\T^m\) with Haar probability \(\mu\). For a single coordinate put
\[
 a_q(x)=\left|q^{-1}\sum_{j=0}^{q-1}e^{2\pi ijx}\right|,\quad
 f_q=a_q^2,\quad z_q(x)=q\|x\|_{\mathbb T},\quad \ell_q=-\log f_q .
\]
Write \(F(x)=\prod_i f_{q_i}(x_i)\). Orthogonality gives \(\int F=c,\ \int F^2=u\). On
\(E=\{F\ge u/(2c)\}\) we have \(\sum_i\ell_i\le D\) and \(a=\mu(E)\ge u/2=ce^{-D}\), since the excluded integral of \(F^2\) is at most \(u/2\). Subscripts \(i\) indicate the width \(q_i\).

Uniformly in \(q\) we use
\begin{equation}
 \ell_q(x)\gtrsim \log(1+z_q(x)^2),\qquad
 \ell_q(x)\lesssim z_q(x)^2\quad(z_q(x)\le1/4).
 \tag{2}
\end{equation}
For \(z\le 1/2\), expand \(1-f\) as the mean of \(1-\cos(2\pi(j-k)x)\), comparable to \(z^2\) by the digit variance. For \(z\le1/4\) the amplitude is bounded below by the cosine of half the arc length. For \(1/2\le z\le1\) use the same lower estimate restricted to \(q/4\le |j-k|\le q/2\), an absolute fraction of pairs. For \(z\ge1\) the sine formula gives \(a_q\le1/(2z)\).

\subsection{A shift by half a step}
Let \(X,X'\) be independent Haar conditioned on \(E\) and \(S=X+X'\). We claim
\begin{equation}
                         I(X;S)=O(D). \tag{3}
\end{equation}
The direct Haar bound \(\log(1/a)\) would include the entire collision entropy. For each coordinate put \(b_i=\mathbb E\ell_i(X_i)\), \(t_i=\min(b_i,1/2)\) and
\[
 h_i(x)=(1-t_i) f_{q_i}(x)+t_i f_{q_i}(x+1/(2q_i)).
\]
Any translate of \(F\) in the ambient torus integrates over \(G\) to at most \(c\), because all Fourier coefficients are nonnegative. Expanding the independent mixture thus gives \(Z=\int_G\prod_i h_i\le c\). It is positive since the product is continuous and positive at zero.

We prove \(\mathbb E[-\log h_i(S_i)]\le C b_i\). Suppress \(i\). If \(b=0\) both coordinates vanish. Otherwise the shifted numerator in the sine formula is a cosine, so
\begin{equation}
 h(x)\ge c_0t/(1+z(x))^2,\qquad h(x)\ge(1-t)f(x) \tag{4}
\end{equation}
with absolute \(c_0>0\), by bounding each denominator by \(\pi(z+1)\) and using continuity. Let \(A_0\) be the event that at least one input has \(z>1/8\). Then \(\Pr(A_0)=O(b)\) by (2). The bound required on this event is an unnormalized integral. Indeed
\[
 \E[1_{A_0}\log(1+z(S))]
 \le 2\log(9/8)\Pr(A_0)
       +2\E[1_{\{z(X)>1/8\}}\log(1+z(X))]=O(b).
\]
Here \(1+z(S)\le(1+z(X))(1+z(X'))\), and the last integrand is controlled by (2). When both are smaller or equal, (2) and the second bound of (4) pay \(O(b)\) in expectation. Hence for \(b\) bounded below the result already follows from (4).

For small positive \(b\) handle the event \(z(X)>1/8\), and then exchange \(X\) and \(X'\). If \(a_q(X)\le b^{1/4}\), the term \(\log(1/b)\) in (4) is at most \(2\ell_q(X)\). If \(z(X')> b^{1/4}/(4\pi)\), the joint event with \(z(X)>1/8\) has probability \(O(b^{3/2})\) by (2) and independence, enough to pay for that logarithm. In the remaining case the elementary Lipschitz bound \(|a_q(S)-a_q(X)|\le2\pi z(X')\) gives \(a_q(S)\ge a_q(X)/2\). The second inequality of (4) now costs only \(\ell_q(X)+O(1)\) on an event of probability \(O(b)\). This proves the claim.

Relative entropy of the \(S\)-law against the probability density \(\prod_i h_i/Z\) implies \(D_{\rm KL}(S\Vert\mu)\ge -O(D)-\log c\). The chain rule
\(I(X;S)=\log(1/a)-D_{\rm KL}(S\Vert\mu)\)
proves (3).

\subsection{Coding all exceptional coordinates}
Code the centred representative \(q_i X_i\) by a blank for \(z_i(X_i)<1/32\), otherwise by its signed bin of length 1/16 on the real line. We claim the whole word has entropy \(O(D)\). Given \(S\), the positions where \(z_i(S_i)\ge1/64\) number \(O(D)\) by (2) on the two inputs. At the others a missed nonblank needs both inputs at scaled distance at least 1/64. Writing \(p_i\) for this one-input probability, the entropy of the missed position set is at most \(\sum_i p_i^2\log(e/p_i^2)=O(\sum_i p_i)=O(D)\). On the candidate positions transmit a blank flag. To specify all nonblank signed indices use a prefix code of length \(O(1+\log(1+z_i(X_i)))\) per nonblank, for example unary length followed by binary digits. The sum is \(O(D)\) pointwise by (2). For the word \(W\) this gives \(H(W\mid S)=O(D)\). Since \(W\) is a function of \(X\), data processing and (3) yield \(H(W)=H(W\mid S)+I(W;S)=O(D)\).

One word therefore has Haar mass \(\ge ce^{-O(D)}\). Subtract a member of its fibre. Each scaled difference has absolute value at most 1/16. Their squared sum is \(O(D)\), since on blank sites use (2) and on the \(O(D)\) other sites use the bin width. Denote the resulting real scaled set by \(B\) and its Haar mass by \(b\). On \(B+B\) reduction modulo \(Q\mathbb Z^m\) is injective and (2) gives \(F(Q^{-1}x)\ge e^{-O(D)}\) there. Thus
\begin{equation}
        b\ge ce^{-O(D)},\qquad \operatorname{mass}(B+B)\le ce^{O(D)}.
 \tag{5}
\end{equation}
All sets can be taken Borel, with compact inner approximation losing a factor at most two before adding.

\section{Returning to the original group}
\begin{proof}[Proof of Theorem~\ref{digit}]
Apply Proposition~\ref{lift} to (5) with \(M=Q^{-1}\Z^m,\ L=Q^{-1}R,\ w=c\), and radius parameter \(O(D)\). The resulting \(R'=QL'\) satisfies \(r'=O(D)\) and \(cV'\le e^{O(D)}\).

For any \(R'\) let \(\Pi\) project off \(Q^{-1}R'\). Work in \(M/Q^{-1}R'\), which maps onto the group generated by the digits. Its free projection is \(\Pi M\), and its torsion order divided by the free covolume is \(V'\) by \eqref{vol}. For any centre \(x\) in the projected space the sum of \(e^{-\pi\|z-x\|^2}\) over projected sites \(z\), with torsion multiplicity, is bounded by
\[
 V'\rho_1(M^*\cap\operatorname{im}\Pi)\le V'\rho_1(\Z)^{r'} .
\]
Indeed Poisson summation gives the first bound, and projection to \(r'\) suitably chosen coordinates is injective on the dual subspace. Dropping the other squared terms gives the second bound.

The free projection of two independent copies added together has centred second moment at most \(r'/6\), since each scaled coordinate has variance at most \(1/12\). Compare the law upstairs to Gaussian weights about its free mean by nonnegativity of relative entropy. Passing to the image gives
\[
 H_2(Y+Y')\le H(Y+Y')\le \log V'+O(r').
\]
Write \(M_0\) for the minimum in Theorem~\ref{digit}. The first part of the proof gives \(M_0=O(D)\). The last display for an arbitrary subrelation gives
\[
 D\le\log 2+H(Y+Y')-H_2(Y)
    \le\log 2+O(M_0),
\]
where the second inequality uses a minimizing subrelation. These bounds and \(D\ge\log2\) give both comparisons. The minimum exists by exterior discreteness at each rank.

For the selected \(R'\), every unit projection of the centred random vector has tail at most \(2e^{-2t^2}\) at distance \(t\), by Hoeffding's inequality. A half-net of the unit sphere of cardinality at most \(5^{r'}\) gives a ball of squared radius \(O(r'+\log(1/\epsilon))\) carrying the claimed probability. Recentring at a captured site at most doubles the radius. Include all torsion, split the free lattice by lifting a basis, and map to the original group. The Gaussian count above also bounds the doubled ball, after multiplication by the exponential of \(\pi\) times its squared radius. In rank zero take the entire finite quotient.
\end{proof}

\begin{cor}\label{criterion}
Suppose \(p(A)\ge\alpha>0\) after translation, for a digit law as above. With \(L_0=\log(2Kn c/\alpha^4)\), the conclusion of Corollary~\ref{proper} holds with rank \(O(L_0)\) and \(\exp O(L_0)\) translates.
\end{cor}
Indeed \(u\ge\alpha^4/(Kn)\) and \(nc\ge\alpha^2\) by Cauchy--Schwarz. With \(\epsilon=\alpha/2\) the host captures at least \(\alpha^2/(4c)\) distinct points of \(A\), with parameter count at most \(ne^{O(L_0)}\). We give the final properness and size adjustment below.

\begin{cor}\label{bits}
For fair bits one has
\[
 H_2(Y)\asymp H(Y)\asymp\min_{R'\le R}\{m-\rk R'+\log\det R'\}.
\]
\end{cor}
\begin{proof}
Here \(V'=2^{r'}\det R'\), and \(\det R'\ge1\). Also \(u\ge c^2\) by Cauchy--Schwarz on the dual. Thus \(D\le\log2+H_2(Y)\). Unless every direction vanishes, conditioning on the other bits shows \(c\le1/2\). Apply the two bounds in the preceding proof and \(H(Y)\le H(Y+Y')\). In the constant case take \(R'=\Z^m\).
\end{proof}

\subsection{A box with readable residues}
Suppose the group generated by \(w_i\) maps to \(\prod_i\Z/q_i\Z\) with \(w_i\) mapping to the respective standard generators. The digit box \(A\) has size \(n=N\). Put \(v_i=q_iw_i\), \(Z=\sum_i\{0,v_i\}\), and \(R_v=\ker(e_i\mapsto v_i)\). Then
\begin{equation}\tag{6}
 K\le |Z|\le K^3,\qquad
 \min_{P\le R_v}\{m-\rk P+\log\det P\}\ll \log K .
\end{equation}
Indeed, for each residue the sums in \(A+A\) lie in a translate of \(Z\), and the zero residue includes all of \(Z\). Thus the translates of \(Z\) by \(A\) are disjoint in \(3A\), whose size is at most \(K^3 n\) by Pl\"unnecke's inequality \cite[Corollary 6.28]{TV}. Apply Corollary~\ref{bits} to the directions \(v_i\), using the entropy upper bound \(\log|Z|\).

For a minimizing \(P\), the digit subrelation \(QP\le R\) preserves the entire residue quotient. Its volume factor is exactly \(n\det P\). The ball argument in Theorem~\ref{digit} therefore captures at least \(11n/12\) sites in a translate of a progression of rank \(O(\log K)\) and doubled parameter count \(n\exp O(1+\log K)\). This additional choice of relations is available because the residues are readable.

\section{Mixed laws}
Manners \cite[Remark 1.6]{Manners} formulates the convex inverse problem using folded Gaussian correlation. Here the Gaussian can be combined with a digit system before measuring collisions. Its additional cost is a ratio of two dual Gaussian masses.
\begin{theorem}\label{mixed}

 Take an arbitrary full Euclidean lattice \(\Lambda\) of any finite rank, a centred discrete Gaussian \(Z\) of weights proportional to \(e^{-\pi\|z\|^2}\) on it, and add an independent homomorphic image of \(Z\) to \(Y\). Use \(c\) and \(u\) for the resulting physical law. Put
\[
 T=\rho_1(\Lambda^*),\qquad J=\log(\rho_{\sqrt2}(\Lambda^*)/T),\qquad
 D_*=\log(2c/u)+J,\qquad
 \rho_s(M)=\sum_{x\in M}e^{-\pi\|x\|^2/s^2}.
\]
The conclusion of Theorem~\ref{digit} about probability, rank and parameter count holds with \(D_*\) replacing \(D\). If a translate gives \(p(A)\ge\alpha>0\), the covering conclusion of Corollary~\ref{criterion} holds with \(L_0+J\) in place of \(L_0\). There is no separate rank bound on either input. Independent uniform noise on a finite subgroup \(H\) is also allowed, by working modulo \(H\), where \(c\) and \(u\) are both multiplied by \(|H|\), then taking the finite subgroup preimage and lifting the free generators. That restores exactly the factor \(|H|\) to the parameter count.

\end{theorem}
\begin{proof} Work on the primal lattice \(M=Q^{-1}\mathbb Z^m\oplus\Lambda\) with physical evaluation sending \(e_i/q_i\) to \(w_i\) and the given map on the other block. Let \(L\) be the evaluation kernel. In the torus of periods \(M^*\) take the annihilator of \(L\). In scaled digit coordinates \(y\) and Gaussian coordinate \(t\), the integrand \(F\) of the preceding spectral argument is now
\[
 \prod_i f_{q_i}(y_i/q_i)\, g(t)^2,
 \qquad g(t)=\rho_1(\Lambda^*+t)/T.
\]
This follows from Poisson summation. By pairing opposite lattice points,
\(g(t)\ge e^{-\pi\|v\|^2}\) for \emph{every} representative \(v\) of \(t\). Also \(g(t)\le1\). On \(E\) as before we have \(g(t)\ge e^{-D_*/2}\). The part of the numerator from representatives with \(\pi\|v\|^2>6D_*\) is at most
\(e^{-3D_*}\rho_{\sqrt2}(\Lambda^*)\le T e^{-2D_*}\)
by centred maximality. Thus each such \(t\) has at least \(T e^{-D_*/2}/2\) representatives inside that radius and at least one.

In the information estimate keep the Gaussian factor \(g^2\) unchanged in the reference density. Its factors and the digit factors all have nonnegative Fourier coefficients. For \(S\) the sum of two chosen short representatives has squared length \(O(D_*)\), giving \(-\log g(S_t)^2=O(D_*)\). The identical information argument therefore gives \(I(X;S)=O(D_*)\). Code only the digits. Take a large fibre, retain \emph{all} the indicated short Gaussian representatives, and subtract one fixed lifted member. For the real set \(B\) obtained this way use raw slice volume divided by
\[
              V=\det(M^*)\det L
\]
as above. This measure counts all lifts. The resulting bounds are
\[
 \operatorname{mass}(B)\ge cT e^{-O(D_*)},\qquad
 \operatorname{mass}(B+B)\le cT e^{O(D_*)}.
\]
Indeed the digit part of \(B+B\) is injective modulo digit periods, and in the Gaussian part a ball of squared radius \(O(D_*)\) contains at most \(e^{O(D_*)}T\) representatives of any one phase by centred Gaussian maximality. On reduction of \(B+B\) we have \(F\ge e^{-O(D_*)}\) by (2) and the Gaussian lower bound. Its Haar measure is therefore at most \(ce^{O(D_*)}\). These multiplicity estimates are valid with mixed kernel relations.

Proposition~\ref{lift} gives a subrelation \(L'\le L\) of codimension \(r'=O(D_*)\) in the ambient space with
\[
        \det(M^*)\det L'\le (cT)^{-1}e^{O(D_*)}.
\]
This is the torsion order of \(M/L'\) divided by the covolume of its free projection \(\Pi M\). For a unit vector the Gaussian input's moment generating function is at most \(e^{t^2/(4\pi)}\) at parameter \(t\) by completing the square and centred maximality. Independence and the digit bound give the same ball capture as above with absolute constants. To count the ball of squared radius \(O(D_*+\log(1/\epsilon))\), use Poisson summation on \(\Pi M\) at width one. The additional factor is
\[
         \rho_1(M^*\cap\operatorname{im}\Pi)\le C^{r'} T.
\]
Indeed for each fixed Gaussian dual coordinate the digit fibre lies in an affine space of dimension at most \(r'\) with coordinates in \(Q\mathbb Z^m\). Project onto injective coordinates and drop the other squared terms to bound that fibre by \(\rho_1(\mathbb Z)^{r'}\). Summing over the Gaussian coordinate proves the estimate. The factor \(T\) cancels, proving the claimed parameter count. For the covering assertion, \(u\ge\alpha^4/(Kn)\) still holds, so \(D_*\le L_0+J\). Use \(\epsilon=\alpha/2\) and the size adjustment of Section 6.\end{proof}
\section{Properness and size adjustment}
\begin{prop}\label{slab}

Let \(\Lambda\) be a lattice of rank \(r\), let \(C=-C\) be a compact convex body, let \(H\) be a finite subgroup of an abelian group \(G\), and let \(\phi:\Lambda\to G\) be a homomorphism. Write \(P=H+\phi(C\cap\Lambda)\). Fix an integer \(s\ge1\). If \(T\subseteq P\), then there is a centered convex coset progression \(P'\), with the same \(H\), of rank at most \(r+1\), satisfying the following bounds.
\begin{itemize}
\item One translate contains at least \([8s(16s+1)^r]^{-1}|T|\) points of \(T\).
\item Its parameter count is at most \(9^r|P|\).
\item The parameter map is injective on the \(s\)-dilate of its body, including the \(H\)-coordinate.

\end{itemize}
Moreover, \(P\) itself contains a centered \(s\)-proper such image of cardinality at least \([8s\cdot9^r(16s+1)^r]^{-1}|P|\). No torsion hypothesis is needed.

\end{prop}
\begin{proof} We use the following packing bound. In a rank \(d\) lattice \(L\) with symmetric convex body \(B\), the points of \(uB\cap L\) are covered by at most \((2u/v+1)^d\) translates of \(vB\cap L\) centered at lattice points, for \(u,v>0\). Select a maximal set of centers in \(uB\cap L\) with differences outside \(vB\). They cover by maximality, and the translates of \((v/2)B\) at the centers have disjoint interiors inside \((u+v/2)B\). For a subgroup lattice use its own real span. The rank-zero case is immediate.

Let \(N=\ker(\Lambda\to G/H)\), \(k=\operatorname{rank}N\), \(M=|N\cap C|\), and \(L_*=|N\cap8sC|\). Then \(1\le L_*\le(16s+1)^k M\). Choose a linear form \(\ell\) by choosing its values on a lattice basis independently Haar modulo 1. Every nonzero lattice vector has Haar phase. With \(\epsilon=1/(8sL_*)\), the probability that a given nonzero \(v\in N\cap8sC\) has \(\|\ell(v)\|_{\mathbb R/\mathbb Z}\le 2s\epsilon\) is \(4s\epsilon\). A union bound lets us fix \(\ell\) avoiding all such events.

For each \(x\in T\), choose \(z_x\in C\cap\Lambda\) representing \(x\bmod H\). The \(M\) points \(z_x+(N\cap C)\) all represent \(x\bmod H\), lie in \(2C\), and their phases are separated by \(>2s\epsilon\). Thus a random circle interval of length \(\epsilon\) catches some representative with probability \(M\epsilon\). Fix an interval catching at least \(M\epsilon |T|\) distinct physical points and choose one caught point \(x_0\). Differences from \(x_0\) belong to \(P'=H+\psi(D\cap(\Lambda\times\mathbb Z))\) for
\[
D=\{(z,j):z\in4C,\ |\ell(z)-j|\le\epsilon\},\qquad \psi(z,j)=\phi(z).
\]
In fact differences between any two caught points belong to \(P'\). To see this, choose lifts and integers so their phases relative to the same interval center differ by at most \(\epsilon\).

If two parameters in \(sD\) collide modulo \(H\), their \(z\)-difference is in \(N\cap8sC\) and its phase has norm at most \(2s\epsilon\). This forces the \(z\)-difference to vanish, after which the difference of the integer coordinates is at most \(2s\epsilon<1\). The \(H\)-coordinates are then equal. Hence \(P'\) is \(s\)-proper, and its parameter count equals \(|P'|\le|H+\phi(4C\cap\Lambda)|\le 9^r|P|\), by packing at \(u=4,v=1\).

For the internal statement cover \(C\cap\Lambda\) by \(9^r\) lattice translates of \((C/4)\cap\Lambda\). The most populated image translate contains at least \(9^{-r}|P|\) distinct elements of \(P\). Move those elements back to the central \(C/4\) image and apply the same proof with \(C/4\). The new body's projection lies in \(C\), so the proper progression lies in \(P\). It contains, after translation, a set of the asserted size, so its cardinality is at least that large. Empty \(T\) needs no capture and may be treated by \(P'=H\).

\end{proof}
\begin{proof}[Completion of Corollary~\ref{criterion} and direct proof of Corollary~\ref{proper}]
Apply Proposition~\ref{slab} with \(s=2\) to the captured points, after removing the translate. We have \(ne^{-O(L_0)}\) points in a translate of a \(2\)-proper body of rank \(r=O(L_0)\) and count \(\le ne^{O(L_0)}\).

Write \(h=|H|\). If \(h\le n\), intersect its body \(C\) with a growing centred ellipsoid whose quadratic form separates the finitely many sites up to sign. The number of sites increases by pairs starting at one. Thus we can choose an intersection \(D\) with at most \(n/h\) sites and at least one third of the smaller of \(n/h\) and \(|C\cap\Lambda|\). Take \(D=C\) if already small enough. By packing, \(D/4\) has at least \(9^{-r}\) times as many sites as \(D\). A maximal family of disjoint lattice translates of these smaller sites with centres in \(C\) has size at most
\[
 |2C\cap\Lambda|/|(D/4)\cap\Lambda|\le e^{O(L_0)} .
\]
Maximality covers \(C\cap\Lambda\) by that many translates of \((D/2)\cap\Lambda\). The double of the new body has count at most \(n\).

If \(h>n\), take successive subgroups \(H_0<H_1\) along a composition series with \(h_0=|H_0|\le n<|H_1|\). In the cyclic quotient take the centred interval of radius \(\lfloor(n/h_0-1)/4\rfloor\) along a generator. Its double has at most \(n/h_0\) parameters and is injective. At radius zero omit the interval axis. In all cases the original interval has at least \(n/(5h_0)\) sites, by the floor inequality. Its lift including \(H_0\) covers \(H\) in \(O(h/n)\) translates, by consecutive intervals on each coset of \(H_1\). There are at most \(ne^{O(L_0)}/h\) outer parameters.

In either case some translate of the resulting progression \(P_0\) contains a set \(T\subset A\) of size \(ne^{-O(L_0)}\) or more. Maximal disjoint translates of \(T\) by points of \(A\) number at most \(Kn/|T|\). Their centres plus \(T-T\) cover \(A\). Since \(T-T\subset P_0[2]\), another packing by \(5^{\rk P_0}\) translates of \(P_0\) suffices. For Corollary~\ref{proper} take the uniform box law, so that \(c\le1/n\) and \(\alpha\ge1/M\).
\end{proof}

\section{Mixtures and sparse jumps}
Arak's one-dimensional estimate, as stated in
\cite[Theorem 4]{Arak}, places the jump measure of a compound
Poisson law of concentration \(\gamma\) near a ternary progression
of rank \(O(1+|\log\gamma|)\), up to exceptional intensity
\(O((1+|\log\gamma|)^3)\). We use a different statistic, which averages the mass of translates over the target itself. For a probability \(q\) define the linear statistic
\[
 Q_A(q)=n^{-1}\sum_{a,b\in A}q(a-b)\in[0,1].
\]
This criterion permits dependence of all parameters on a common random index.
\begin{theorem}\label{mix}
Suppose the probability \(q=\E q_t\) is a mixture in the sense of measures, where each \(q_t\) is a law of Theorem~\ref{mixed} with Fourier transform in \([0,1]\) and heat increment \(J_t\). Suppose \(Q_A(q)\ge a>0,\ q(0)=c\), and \(\E e^{J_t}\le B\). The covering conclusion holds with rank \(O(L)\) and \(e^{O(L)}\) translates for \(L=\log(2KB(1+nc)/a)\).
\end{theorem}
\begin{proof}
For each component, integration on the compact dual of its discrete group gives \(\|q_t\|_2^2\le q_t(0)\), since \(\widehat q_t^2\le\widehat q_t\). Hence the expected collision is at most \(c\). The event \(Q_A(q_t)\ge a/2\) has probability at least \(a/2\). Markov's inequality excludes a set of probability at most \(a/4\) to ensure both \(\|q_t\|_2^2\le8c/a\) and \(e^{J_t}\le8B/a\). Fix a surviving component. Some \(b\in A\) satisfies \(q_t(A-b)\ge a/2\). Theorem~\ref{mixed} and Corollary~\ref{criterion} now apply, with total cost \(O(L)\).
\end{proof}
\begin{cor}
Allow the independent sum in Theorem~\ref{mixed} to include any finite number of random variables \(V_i\) with \(\Pr(V_i=V_i')\ge1/2\), compound Poisson variables of arbitrary discrete jump laws and intensities, and one independent arbitrary discrete residual of collision entropy \(b\). For the resulting law \(p\), write \(c=\|p\|_2^2,\ \alpha=p(A)>0\) after translation. The covering cost in the preceding theorem can be taken to be
\[
 O\big(\log(2Kn c/\alpha^4)+J+b\big).
\]
\end{cor}
\begin{proof}
First omit the residual. With \(\widetilde p(x)=p(-x)\) and \(q=p*\widetilde p\), we have \(q(0)=c\). Ruzsa's triangle inequality gives \(|A-A|\le K^2n\). Restricting \(p\) to \(A\) and applying Cauchy--Schwarz gives
\[
 Q_A(q)=n^{-1}\|p*\ind_{-A}\|_2^2\ge
 n^{-1}(\alpha n)^2/|A-A|\ge\alpha^2/K^2.
\]
For \(d_i=\cL(V_i-V_i')\) choose a direction with law \(2d_i-\delta_0\). Multiplying it by the difference of two independent fair bits gives exactly \(d_i\), including at elements of order two. For a compound Poisson variable of intensity \(\lambda\), draw a Poisson number of directions of mean \(4\lambda\) independently from the jump law. Each contributes the characteristic function \((1+\Re\chi(V))/2\) for the corresponding fair pair. Averaging the product gives \(\exp(2\lambda(\E\Re\chi(V)-1))\), as required.

Conditionally on the directions, retain the two opposite copies of every original digit and the orthogonal double of the Gaussian, of increment \(2J\). The resulting transform is in \([0,1]\). Apply Theorem~\ref{mix}, using \(nc\ge\alpha^2\). Finally if \(p=p_0*v\) includes the residual, independent coincidences give \(c\ge e^{-b}\|p_0\|_2^2\), and some shift of \(p_0\) has mass at least \(\alpha\) on \(A\). This proves the assertion.
\end{proof}
\section{The converse at a prescribed collision probability}
\label{sec:calibration}

The normalizations of the two sides can be made identical. This matters when comparing candidate laws, since their peaks can be much larger than their collision probabilities. For the relation with the folded Gaussian formulation of the inverse problem see \cite[Remark 1.6]{Manners}.

\begin{theorem}\label{calibrate}
Let a translate of a proper convex coset progression \(H+\phi(C\cap\Lambda)\) of rank \(r\) and count at most \(Mn\), \(M\ge1\), meet \(A\) in at least \(\alpha n>0\) points. There is a translated sum of independent Haar noise on a finite subgroup and a homomorphic image of a centred lattice Gaussian, of lattice rank at most \(\max(1,r)\), whose law satisfies
\[
             \|p\|_2^2=1/n,\qquad
             p(A)\ge e^{-O(r+1)}\alpha/M .
\]
The dual heat increment is at most \(\max(1,r)(\log 2)/2\).
\end{theorem}
\begin{proof}
Write \(L=H+\phi(\Lambda)\). We may work in the finitely generated group spanned by the data. First observe that in a chain of groups obtained by adjoining generators, starting at a finite subgroup of order less than \(n\), we can realize collision \(1/n\) at the first crossing of \(n\). Use Haar measure on the preceding group and a Gaussian integer multiple of the new generator. On the cyclic quotient the collision varies continuously from one to the reciprocal order, interpreted as zero for an infinite quotient. This follows by Riemann sums in residue classes, or by the vanishing peak on the infinite cyclic group. At a finite endpoint of order exactly \(n\) take Haar measure. For \(n=1\) take a translated point mass.

If \(|H|\ge n\), use this construction inside \(H\). Some coset of \(H\) contains at least \(\alpha n/|C\cap\Lambda|\) contacts. Averaging over translations inside that coset gives mass at least \(\alpha/M\). If \(|L|<n\), start at \(L\) and adjoin generators until crossing \(n\). The law is uniform inside each \(L\)-coset. Its largest coset mass is at least the sum of squared coset masses, namely \(|L|/n\). Translate this coset onto the one containing the contacts to obtain mass at least \(\alpha\). For \(|L|=n\) Haar measure on the translated group suffices.

It remains to consider \(|H|<n<|L|\). Use the two-sided ellipsoid covering comparison in \cite{Manners}. There is a centred ellipsoid \(E\) such that \(C,E\) cover each other in \(e^{O(r)}\) translates. Select a translate of \(E\) on which at least \(\alpha e^{-O(r)}n\) contacts have representatives. Subtract one representative. The differences lie in \(2E\), and
\[
 |2E\cap\Lambda|\le e^{O(r)}|C\cap\Lambda|.
\]
Indeed cover \(2E\) by translates of \(2C\), subtract a lattice point in each occupied translate, and use the packing bound of Proposition~\ref{slab} on \(4C\). Choose Euclidean coordinates in which \(2E\) is the ball of radius \(\sqrt r\).

Let \(D_t\) have weights proportional to \(e^{-\pi\|x\|^2/t^2}\) on this lattice and let \(P_t\) be its image convolved with Haar measure on \(H\). Differentiating Poisson summation gives \(\E_{D_1}\|x\|^2\le r/(2\pi)\), so at least half the mass is in that ball. The peak is at zero by shifted Gaussian maximality on the kernel of the map to \(L/H\), with orthogonal displacement only decreasing the sum. Hence \(P_1(0)\ge e^{-O(r)}/(Mn)\). For any represented site \(y\) with a lift of length at most \(\sqrt r\), pairing opposite kernel points gives
\[
 P_t(y)\ge P_t(0)e^{-\pi r/t^2}.
\]
Thus a translate of \(P_1\) has the claimed mass bound.

The collision of \(P_t\) tends to \(1/|H|\) as \(t\downarrow0\). As \(t\to\infty\), its peak tends to \(1/|L|\), with the same convention as above. Indeed divide the Gaussian mass on the kernel by that on \(\Lambda\) and by \(|H|\), then use Poisson summation in each span. Collision is at most the peak. Continuity now gives \(t>0\) with collision \(1/n\). If \(t\ge1\), we have \(P_t(0)\ge1/n\) and the displayed inequality suffices. For \(t<1\), pairing opposite summands in the convolution gives
\[
 (D_1*D_t)(x)\ge D_1(x)
 \frac{\rho_{t/\sqrt{1+t^2}}(\Lambda)}{\rho_t(\Lambda)}
 \ge 2^{-r/2}D_1(x).
\]
The last step uses that \(\rho_t/t^r\) is nonincreasing by Poisson summation. Projection and idempotence of Haar measure give the same comparison for \(P_1*P_t\). This is an average of translates of \(P_t\), so a single translate works. The same dilation inequality gives the heat bound in every case.
\end{proof}

\begin{cor}\label{equiv}
At polynomial cost the following two assertions for a family of finite sets are equivalent.
\begin{enumerate}
\item Every \(A\) is covered by \((2K)^{O(1)}\) translates of one \(2\)-proper convex coset progression of rank \(O(\log(2K))\) and doubled parameter count at most \(n\).
\item There is a translated law of Theorem~\ref{calibrate} of rank \(O(\log(2K))\) with collision exactly \(1/n\) and \(p(A)\ge(2K)^{-O(1)}\).
\end{enumerate}
\end{cor}
\begin{proof}
Choose the most populated translate in the first assertion and apply Theorem~\ref{calibrate}. Conversely use Theorem~\ref{mixed} with no digits, together with the size adjustment in Section 6.
\end{proof}

\begin{cor}\label{entropyversion}
For arbitrary \(A\) let \(X,X'\) be independent uniform elements and set \(D_e=1+H(X-X')-\log n\). There is a translated lattice Gaussian image with independent subgroup noise such that
\[
 \rk\Lambda=O(D_e),\qquad \|p\|_2^2=1/n,\qquad
 p(A)\ge\exp[-O(D_e\log(2D_e))].
\]
In particular the polynomial covering conclusion holds whenever \(D_e\log(2D_e)=O(\log(2K))\).
\end{cor}
\begin{proof}
The normalized additive energy is \(n\|\cL(X-X')\|_2^2\ge e^{1-D_e}\), by comparison of collision and Shannon entropy. The polynomial Balog--Szemer\'edi--Gowers theorem \cite[Theorem 2.31]{TV} gives a subset \(B\) of size at least \(ne^{-O(D_e)}\) and doubling at most \(e^{O(D_e)}\). Apply \cite[Section 6, Corollary 6.1]{Internal} to \(B\). The resulting proper progression has rank \(O(D_e)\), at most \(n\exp(O(D_e\log(2D_e)))\) parameters and at least \(n\exp(-O(D_e\log(2D_e)))\) contacts with \(A\). Apply Theorem~\ref{calibrate} at the original cardinality \(n\). The last assertion follows from Corollary~\ref{equiv}.
\end{proof}
By \(|A-A|\le K^2n\) we always have \(D_e\le1+2\log K\). The logarithmic loss in this argument enters before the collision calibration.

\subsection{Testing the overlap on a smaller sample}
For a probability \(\lambda\) on a finite abelian group put
\(Q_\lambda(f)=n\sum_{x,y}\lambda(x)\lambda(y)f(x-y)\), with \(n=|A|\) fixed. Write \(\mu=U_A\), so \(Q_\mu=Q_A\). Suppose \(\|\widehat\nu-\widehat\mu\|_\infty\le\epsilon\). For every random probability law \(p\) with \(0\le\widehat p\le1\) and \(\E n\|p\|_2^2\le B\),
\[
 (\E Q_A(p))^2-2\epsilon B
 \le \E Q_\nu(p*\widetilde p)
 \le \E Q_A(p)+2\epsilon B.
\]
Indeed \(n|\widehat\mu|^2\) is a probability density on the dual under normalized Haar measure. Jensen's inequality and \(0\le\widehat p^2\le\widehat p\) bound \(Q_A(p*\widetilde p)\) between \(Q_A(p)^2\) and \(Q_A(p)\). Replacing \(\mu\) by \(\nu\) costs at most \(2\epsilon n\int|\widehat p|^2\) by the difference of squared moduli. Take expectations. This estimate holds simultaneously, so one may fit the law after seeing the sample. In particular \(\epsilon\le a^2/(4B)\) suffices to detect a score \(a\) at resolution \(a^2/2\). By \cite[Theorem 1.3]{Induced} one may use a probability supported on \(O(K\log(2n)/\epsilon^2)\) original sites. The problem of finding the law from arbitrary small doubling remains open.

\section{Independent factors of bounded doubling}\label{sec:blocks}

For general summands we will construct a single Gaussian image by
retaining many frequencies on which the summands and the target
are simultaneously visible. Recall that \(Q_A(q)\) averages the
mass of \(A-y\) over \(y\in A\), and that \(\widetilde p(x)=p(-x)\).

\begin{theorem}\label{blocks}
Let \(\mu_i\) be probability laws of finite support \(B_i\)
in abelian groups, with
\[
                |B_i+B_i|\,\|\mu_i\|_2^2\le\kappa .
\]
Apply a Freiman map of order two to each of the independent
variables and sum in \(G\). Allow a translation and an independent
homomorphic image of a centred lattice Gaussian on \(\Lambda\)
as in Theorem~\ref{mixed}. For the law \(p\) of the result put
\[
 \begin{split}
 c&=\|p\|_2^2,\qquad \beta=Q_A(p*\widetilde p),\\
 b&=\log\frac{4(1+nc)}{\beta}+J,\qquad
 J=\log\frac{\rho_{\sqrt2}(\Lambda^*)}{\rho_1(\Lambda^*)}.
 \end{split}
\]
Use the zero lattice in the absence of a Gaussian. If there are
no finite factors, their product transform is one and all
restrictions indexed by these factors are vacuous. There is a
centred lattice Gaussian image with independent uniform noise
on a finite subgroup, of free rank \(O_\kappa(b)\), whose law
\(q\) satisfies
\[
 q(0)=\|q\|_\infty\le e^{O_\kappa(b)}/n,\qquad
 Q_A(q)\ge e^{-O_\kappa(b)}.
\]
In particular \(A\) is covered by \(e^{O_\kappa(b+\log K)}\)
translates of a \(2\)-proper symmetric convex coset progression
of rank \(O_\kappa(b+\log K)\) and doubled parameter count at
most \(n\).
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{product}]
The rectangle argument in Section 1 supplies the independent
factors. For their uniform laws the hypothesis on \(\mu_i\)
is exactly \(|B_i+B_i|\le\kappa |B_i|\). We have \(nc\le1\)
and \(\beta\ge p(A)^2/K^2\ge1/(KM)^2\) by Section 7.
Thus \(b+\log K=O(\log(2KM))\).
\end{proof}

Even when evaluation folds the product of \(N=\prod_i|B_i|\)
sites, suppose every point of \(A\) has at least \(l>0\)
representations and no point of \(G\) has more than \(u\).
Then \(c\le u/N\) and \(p(A)\ge nl/N\). The logarithmic cost
is \(O_\kappa(\log(2Ku/l)+\log(N/(nl)))\). In particular
uniform multiplicity cancels completely.

\begin{cor}\label{blockjumps}
Theorem~\ref{blocks} also allows independent summands of collision
probability at least \(1/2\) and independent compound Poisson
summands with arbitrary discrete jumps and intensities.
\end{cor}
\begin{proof}
Use the random directions of Section 7 for the extra terms.
Conditionally on the directions let \(p_t\) use one fair bit
per direction in addition to the original factors and Gaussian.
Then \(p*\widetilde p=\E(p_t*\widetilde p_t)\). The mean
collision is \(c\), and the mean of the corresponding scores
\(\beta_t\) is \(\beta\). The event \(\beta_t\ge\beta/2\)
has probability at least \(\beta/2\), while collision exceeding
\(4c/\beta\) has probability at most \(\beta/4\). Apply
Theorem~\ref{blocks} at a common choice with
\(\kappa\) increased to at least two. The Gaussian is unchanged
and the new \(b\) is \(O(b)\).
\end{proof}

\subsection{One summand at small frequencies}
For each factor use the integral group freely generated by its
sites modulo all pair identities and with one site set to zero.
Its atom set has the same size and doubling as the original set,
by evaluation back to the original group after anchoring. Each
given Freiman map extends to a homomorphism after translation.
We work on these groups and on the finitely generated subgroup of
\(G\) containing all the data. A character on \(G\) can be
restricted along each evaluation.

For one factor write \(\mu,B\) for the law and atom set.
Use \(e(t)=\exp(2\pi i t)\), \(f(\chi)=|\widehat\mu(\chi)|^2\)
and \(d(\chi)^2=1-f(\chi)\). For independent \(X,X'\) of law
\(\mu\), \(2d(\chi)^2=\E|1-e(\chi(X-X'))|^2\).
Thus \(d\) obeys the triangle inequality. Also
\[
 \big||\widehat\mu(x)|-|\widehat\mu(y)|\big|
       \le\sqrt2\,d(x-y)
\]
by rotating \(e((x-y)(X))\) to have nonnegative mean and taking
the mean squared distance to one.

\begin{lemma}\label{onechart}
There are a finite subgroup \(H_B\) of the atom group and a
homomorphism from a Euclidean lattice \(M_B\) into that group
with the following properties. Its rank is \(O_\kappa(1)\)
and \(M_B^*\) has minimum nonzero length at least \(c_\kappa>0\).
\begin{enumerate}
\item If \(d(\chi)\le c_\kappa\), then \(\chi\) kills \(H_B\)
and its restriction to \(M_B\) has a representative modulo
\(M_B^*\) of norm at most \(C_\kappa d(\chi)\).
\item If \(\chi\) kills \(H_B\) and admits such a representative
of norm at most \(c_\kappa\), then \(f(\chi)\ge1/2\).
\item For \(0<v\le1\), the ball \(d\le v\) in the atom dual has
Haar probability at least \(c_\kappa v^{C_\kappa}/|B|\).
\end{enumerate}
\end{lemma}
\begin{proof}
The sites with \(\mu(x)\ge1/(2|B|)\) have total mass at least
\(1/2\), so their number is at least \(1/(4\|\mu\|_2^2)\).
Their doubling is at most \(4\kappa\). Apply the simultaneous
lifting theorem of \cite[Introduction, (1)--(2)]{Internal}
at fixed penalty to this set. Write \(M_0\) for its free lattice
in joint covariance coordinates and \(H_B\) for the evaluated
torsion. The first law has atoms \(O_\kappa(1)/|B|\), hence
is bounded by \(C_\kappa\mu\). Testing about the mean under
\(\mu\) bounds its phase variance by \(C_\kappa d(\chi)^2\).
This gives (1) on \(M_0\). Its dual minimum is bounded below
by the integer-reading argument of \cite[Section 7]{Internal}.
Indeed a sufficiently short dual vector has very small variance
in both colours, forcing both integer readings constant by the
quotient estimate there. Their differences generate the lattice.

The free coordinates have bounded second moment about their mean,
since their covariance is bounded by the identity and the rank
is \(O_\kappa(1)\). Retain sites \(C\) in a ball of radius
\(O_\kappa(1)\) carrying at least half the first law.
Then \(|C|\gg_\kappa |B|\) and \(\mu(C)\gg_\kappa1\).
A maximal disjoint family \(t_j+C\), \(t_j\in B\), has
\(m=O_\kappa(1)\) members by counting in \(B+B\). Partition
\(B\) by the covering sets \(t_j+C-C\). Fix \(x_0\in C\).
Each site in cell \(j\) satisfies
\[
 x-x_0=t_j-x_0+\phi_0(z)+h,\quad z\in M_0,\quad
 \|z\|\ll_\kappa1,\quad h\in H_B ,
\]
where \(\phi_0\) denotes free evaluation.

Adjoin unit orthogonal axes for \(t_j-x_0\) on cells of
\(\mu\)-mass at least \(1/(100m)\). If \(d(\chi)\) is small,
each such cell and \(C\) contain a point within
\(O_\kappa(d(\chi))\) of the mean phase, by averaging.
All differences within \(C\) have phase of this order by the
lift on \(M_0\). The display now gives the bound on each added
axis, proving (1) on the enlarged lattice \(M_B\). Conversely
a sufficiently short representative controls the phases relative
to \(x_0\) on at least \(99/100\) of the mass, giving (2).

For (3) adjoin also the remaining offsets, obtaining \(M'\).
The heat estimate (2) of \cite{Internal} gives
\(|H_B|\rho_1(M_0)\ll_\kappa |B|\).
Indeed at a sufficiently large time depending only on \(\kappa\),
the entropy estimate and (14) there give collision
\(\gg_\kappa1/|B|\) and an omitted term at most half this
collision. The heat sum at that time dominates \(\rho_1(M_0)\).
Hence \(1/\det M'=1/\det M_0\le\rho_1(M_0)\) by Poisson.
Conditioned on killing \(H_B\), the restrictions have Haar law
on a subgroup of the dual torus of \(M'\).
For small \(w\), disjoint ambient \(w/2\)-balls bound the size
of a maximal \(w\)-separated family in this subgroup by
\(C_\kappa w^{-\rk M'}/\det M'\), using the dual minimum.
The \(w\)-balls cover the subgroup. Take \(w=c'_\kappa v\)
so the displayed site expressions give \(d\le v\), and include
the probability \(1/|H_B|\) of killing \(H_B\).
\end{proof}

\subsection{Doubling of the entire large spectrum}
Write \(|\cdot|\) for normalized Haar measure on a compact dual.
There is a useful estimate for an arbitrary finite set \(A\).
If \(f_A=|\widehat U_A|^2\) and \(S_t=\{f_A\ge t\}\), then
\[
 |S_t+S_t|\le K/(nt^2),\qquad |S_{1/(2K)}|\ge 1/(2Kn).
\]
In particular the entire spectrum at this threshold has doubling
at most \(8K^4\). Here and below \(U_A\) denotes the uniform
probability on \(A\).

To see this, for any law \(\mu\) as in the lemma let
\(m=1/\|\mu\|_2^2\) and \(h_0=m(f*f)\) on its own dual. Then
\begin{equation}\tag{M}\label{modulate}
                 h_0(x+y)\ge f(x)f(y)/\kappa .
\end{equation}
Indeed put \(s=x+y\) and consider
\(\mu*(e(-s(\cdot))\mu)\) on the original group.
Its squared Fourier modulus at \(x\) is \(f(x)f(y)\), and its
squared norm is \((f*f)(s)\) by Parseval. Cauchy--Schwarz on
the at most \(\kappa m\) sites in \(B+B\) proves
\eqref{modulate}. Apply it to \(U_A\) and integrate, using
\(\int h_0=1/n\). The lower bound follows from
\(\int f_A^2\ge1/(Kn)\) and \(\int f_A=1/n\).

\subsection{Coding the exceptional coordinates}
We prove Theorem~\ref{blocks}. On the physical dual write
\[
 F=|\widehat p|^2=g^2\prod_i f_i,\qquad
 g(\chi)=\rho_1(\Lambda^*+\xi)/T,\qquad T=\rho_1(\Lambda^*),
\]
where \(f_i\) is evaluated on the restriction to factor \(i\)
and \(\xi\) represents the restriction to the Gaussian lattice.
By Parseval, \(\int F=c\) and \(n\int F f_A=\beta\).
In particular \(0<\beta\le\min(1,nc)\). Take
\[
 E=\{F\ge\beta/2,\ f_A\ge\beta/(4nc)\}.
\]
The two exclusions cost at most \(3\beta/4\) in the second
integral including its factor \(n\), so \(|E|\ge\beta/(4n)\).
On \(E\) we have \(\sum_i\ell_i\le b\) for
\(\ell_i=-\log f_i\). Also there are at least \(Te^{-b}/2\)
Gaussian representatives with \(\pi\|\xi\|^2\le6b\), and at
least one, by the Gaussian tail argument of Section 5.

Take independent Haar points \(X,Y\) conditioned on \(E\),
and put \(S=X+Y\). The preceding spectrum bound gives
\(I(X;S)\le\log(|E+E|/|E|)\ll b+\log K\).
We need the sharper estimate \(I(X;S)\ll_\kappa b\) for
the Gaussian assertion. We use \eqref{modulate} in place of
the half-step shift of Section 3.

Suppress the factor index and set \(u=\E\ell(X)\),
\(t=\min(u,1/2)\), \(h=(1-t)f+t h_0\). We claim
\(\E[-\log h(S)]\ll_\kappa u\).
For \(u=0\) the two restrictions have distance zero to the
identity. For \(u\) bounded below use \eqref{modulate}.
For small \(u>0\), when \(d(X),d(Y)\le1/8\), the cost is
\(O(u+d(X)^2+d(Y)^2)\) by the triangle inequality.
Consider \(d(X)>1/8\), of probability at most \(64u\).
If \(f(X)\le\sqrt u\), then \(\log(1/u)\le2\ell(X)\)
pays for the coefficient of \(h_0\) in \eqref{modulate}.
If \(d(Y)>u^{1/4}/4\), the joint probability is \(O(u^{3/2})\)
by independence, again enough for the logarithm. In the remaining
case the amplitude oscillation estimate gives \(f(S)\ge f(X)/4\).
The same bounds with \(X,Y\) exchanged prove the claim.

Each \(h_i\) is an average of translates of \(f_i\), since
\(m_i f_i\) is a probability density on the factor dual.
The integral of \(g^2\prod h_i\) on the physical dual is at
most \(c\). Indeed arbitrary translations in the separate
duals insert unit phases in the Fourier expansion whose original
coefficients are nonnegative and absolutely summable.
Two short representatives give \(-\log g(S)^2\ll b\) by
opposite-point pairing. Relative entropy against the normalized
product therefore gives
\[
 I(X;S)=\log(1/|E|)-D_{\rm KL}(\cL(S)\Vert{\rm Haar})
     \le\log(c/|E|)+O_\kappa(b)=O_\kappa(b).
\]

Fix a small \(v>0\) depending only on \(\kappa\).
For each factor a maximal \(v/4\)-separated set in
\(\{f\ge e^{-j}\}\) has at most \(e^{O_\kappa(1+j)}\)
points. The balls of radii \(c'v e^{-j/2}\) about them are
disjoint and satisfy \(f\ge e^{-j}/4\). Use
Lemma~\ref{onechart}(3) and \(|B|\int f\le\kappa\).
Record a blank if \(d_i(X)\le v/4\), and otherwise record
\(j=\lceil\ell_i(X)\rceil\) in unary and a covering centre at
that level. Given the nonblank positions the total length is
\(O_\kappa(b)\), since each nonblank costs a fixed positive
amount of \(\ell_i\). Given \(S\), there are \(O_\kappa(b)\)
positions with \(d_i(S)>v/8\). A nonblank outside this list
requires both \(d_i(X),d_i(Y)>v/8\). The missed set has entropy
at most \(C\sum_i\Pr(d_i(X)>v/8)=O_\kappa(b)\) by independence,
subadditivity and \(h_{\rm bin}(x)\le C\sqrt x\).
Thus the conditional entropy of the word given \(S\) is
\(O_\kappa(b)\), and the information bound gives the same
unconditional estimate. Take a compact part \(E_0\) of a
largest fibre. We obtain
\[
 |E_0|\ge e^{-O_\kappa(b)}/n,\qquad
 d_i(x-y)\le v\quad(x,y\in E_0,\ \text{all }i).
\]

\section{Four differences and a common Gaussian}\label{sec:window}
The coordinates of Lemma~\ref{onechart} control most of each
factor. The remaining small exceptional probabilities could add
up over many factors. We use four independent differences
\(W_{ij}\), \(1\le j\le4\), of independent sites with law
\(\mu_i\), evaluated in \(G\). For any fixed character,
\[
 \E\prod_{j=1}^4\cos^2(\pi\chi(W_{ij}))
       =\left(\frac{1+f_i(\chi)}2\right)^4\le f_i(\chi)
                \qquad(f_i(\chi)\ge1/2).
\]
The inequality follows by differentiating
\(4\log((1+x)/2)-\log x\) on \([1/2,1]\).
The right side now multiplies over the factors with constant one.

Take \(H\) to be the sum of the images of the \(H_{B_i}\).
Form \(M\) as the orthogonal sum of \(\Lambda\), the \(M_{B_i}\)
and one unit axis per random difference. Write \(\phi:M\to G\)
for the combined evaluation. Call the summands other than
\(\Lambda\) ordinary blocks. Choose \(a\in(0,1/10)\) depending
only on \(\kappa\) such that their dual minima exceed \(10a\)
and Lemma~\ref{onechart}(2) applies at \(2a\).
Let \(Z\) consist of all characters killing \(H\) with a
representative of \(\chi\phi\) of squared norm at most
\(C_0 b\) and norm at most \(2a\) in each ordinary block.
Here \(C_0=C_0(\kappa)\) will be fixed below. On \(Z\) all
\(f_i\ge1/2\), and both \(g^2\) and the product of the
cosine squares over all probes are at least \(e^{-O(C_0 b)}\).
Use the preceding inequality on the deterministic set
\(\bigcap_i\{f_i\ge1/2\}\) and integrate to obtain
\[
                         \E |Z|\le e^{O_\kappa(b)} c .
\]

Fix \(x_*\in E_0\). For \(x\in E_0\) put \(y=x-x_*\).
We have \(\sum_i d_i(y)^2\le4b\). Choose \(v\) small enough
that \(y\) kills \(H\) and has representatives on all
\(M_{B_i}\) of individual norm at most \(a/4\) and total
squared norm \(O_\kappa(b)\). On \(\Lambda\) subtract one
fixed short representative of \(x_*\) from every short one of
\(x\). For each random difference
\(\E\|y(W_{ij})\|_{\T}^2\le C d_i(y)^2\).
Thus the probability of exceeding \(a/4\) in distance is
at most \(Ca^{-2}d_i(y)^2\), individually below \(1/2\).
By independence all the distances are at most \(a/4\) with
probability at least \(e^{-O_\kappa(b)}\). Under this conditioning
each second moment increases by at most a factor two. Markov
therefore allows us to fix \(C_0\) so that, with probability
at least \(\delta=e^{-O_\kappa(b)}\), there are at least
\(Te^{-b}/2\) representatives of \(y\) of squared norm
\(\le C_0b/4\) and norm \(\le a/4\) in each ordinary block.

The expected retained fraction of \(E_0-x_*\) is at least
\(\delta\). With probability at least \(\delta/2\) the fraction
is at least \(\delta/2\). Apply Markov to \(|Z|\) with failure
probability \(\delta/4\). Fix a joint choice, retaining a compact
set \(E_1\subseteq E_0-x_*\). We have
\[
              |E_1|\ge e^{-O_\kappa(b)}/n,\qquad
              |Z|\le e^{O_\kappa(b)}/n .
\]

\subsection{Keeping the original Fourier weights}
Put \(L=\ker(M\to G/H)\), \(U=(\operatorname{span}L)^\perp\)
and \(\mathcal D=U\oplus L^*\). The restriction map
\(\iota:H^\perp\to\mathcal D/M^*\) is onto by character extension.
Count all representatives, using the original Haar probability
restricted to \(H^\perp\), of mass \(1/|H|\). Thus
\[
 \nu(C)=\int_{H^\perp}
       \#\{z\in C:z\bmod M^*=\iota(\chi)\}\,d\chi .
\]
This is the measure in Section 2 divided by \(|H|\).
Let \(\omega(\iota(\chi))\) be the fraction of the fibre belonging
to \(E_1\), measured by normalized Haar on \(\ker\iota\), and
extend it periodically to \(\mathcal D\).

Let \(B\subset\mathcal D\) have the constraints
\(\|z\|^2\le C_0b/4\) and norm at most \(a/4\) in each
ordinary block. Then
\[
 \int_B\omega\,d\nu\ge Te^{-O_\kappa(b)}/n,\qquad
 \nu(B+B)\le Te^{O_\kappa(b)}/n .
\]
For the first inequality count the retained representatives.
For the second, every character over a point of \(B+B\)
belongs to \(Z\). Ordinary representatives are unique there,
and shifted Gaussian maximality bounds the remaining multiplicity
by \(Te^{\pi C_0 b}\). The same upper bound holds for \(\nu(B)\).
Consequently the part of \(B\) with \(\omega\ge e^{-C_1b}\)
has measure at least \(Te^{-O_\kappa(b)}/n\) for sufficiently
large \(C_1=C_1(\kappa)\).

Apply Corollary~\ref{slicer} to a compact subset of this part
of at least half its measure, with \(w=T/n\) and radius
parameter increased to \(C_\kappa b\). It gives a set \(B_1\)
of measure at least \(Te^{-O_\kappa(b)}/n\) with
\[
          B_1-z_*\subset V=U\oplus W,\qquad \dim V=O_\kappa(b),
\]
where \(z_*\in B_1\) and \(W\) is spanned by elements of \(L^*\).
Choose \(\chi_*\in H^\perp\) restricting to \(z_*\) modulo \(M^*\).

\subsection{Evaluation of the Gaussian}
The orthogonal complement of \(W\) in \(\operatorname{span}L\)
is spanned by the elements of \(L\) annihilating the indicated
generators of \(W\). Thus \(L\cap V^\perp\) has finite index
in \(M\cap V^\perp\), and
\(H'=H+\phi(M\cap V^\perp)\) is finite. For the orthogonal
projection \(P\) onto \(V\), \(PM\) is a lattice with dual
\(D_0=V\cap M^*\). Evaluation modulo \(H'\) descends to \(PM\).
Lift the images of a basis to \(G\) and apply this homomorphism
to the centred Gaussian on \(PM\) of weights \(e^{-\pi\|x\|^2}\).
Add independent Haar noise on \(H'\), obtaining \(q\).

For \(\chi\in H^\perp\) a representative in \(V\) exists precisely
when \(\chi\) kills \(H'\), by duality for \(PM\). Poisson gives
\[
 \widehat q(\chi)=\frac{1}{\rho_1(D_0)}
   \sum_{\substack{z\in V\\z\bmod M^*=\iota(\chi)}}e^{-\pi\|z\|^2}
     \qquad(\chi\in H^\perp),
\]
with zero transform off \(H^\perp\). We claim
\[
                  Te^{-O_\kappa(b)}\le\rho_1(D_0)
                                      \le Te^{O_\kappa(b)} .
\]
For the upper bound fix the \(\Lambda^*\) component. Project
the remaining affine fibre injectively onto at most \(\dim V\)
ordinary blocks, each time choosing a block reducing the kernel
dimension. Dropping the other squared norms bounds the sum by
the product of those blocks' dual theta masses, each
\(O_\kappa(1)\) by separation and bounded dimension. Sum over
\(\Lambda^*\). For the lower bound, \(B_1-z_*\) lies above
restrictions in \(Z\), and every restriction has at most
\(e^{\pi C_0b}\rho_1(D_0)\) such representatives by shifted
maximality. Compare \(\nu(B_1-z_*)=\nu(B_1)\) with \(|Z|\).

In the integral of \(f_A(x_*+\chi_*+\chi)\widehat q(\chi)\)
keep the representatives in \(B_1-z_*\). Their weights are
at least \(e^{-\pi C_0 b}/\rho_1(D_0)\), and the conditional
mean of the first factor on each fibre is at least
\(e^{-C_1 b}\beta/(4nc)\) by the definition of \(\omega\).
The integral is therefore at least \(e^{-O_\kappa(b)}/n\).
Translating the argument of \(f_A\) cannot increase this integral,
since \(f_A\) and \(\widehat q\) have nonnegative Fourier
coefficients. The unshifted integral is \(Q_A(q)/n\).

\subsection{The physical peak}
It remains to estimate
\[
 q(0)=\|q\|_\infty=
 \frac{1}{\rho_1(D_0)}\int_{V\cap\mathcal D}
                         e^{-\pi\|z\|^2}\,d\nu(z).
\]
The domain is \(U\oplus(W\cap L^*)\), with all the continuous
directions of \(\nu\). Replacing \(\pi\) by \(\pi/2\) in the
exponent increases the integral by at most \(2^{\dim V/2}\)
by scaling on \(U\) and Poisson on the lattice. Hence at least
half the integral is in a ball of radius \(C_2\sqrt b\) for
large enough \(C_2=C_2(\kappa)\).

Cover this ball in \(V\) by \(e^{O_\kappa(b)}\) sets of diameter
at most \(\sqrt{C_0 b}\) and diameter at most \(a\) in each
ordinary block. To prove this bound, intersect the ball of
radius \(\sqrt{C_0 b}/4\) with strips \(|z_j|\le a'\) on
every ordinary scalar coordinate in orthonormal block bases.
Take \(a'\) so small that four times a strip half-width times
the square root of the largest ordinary dimension is at most \(a\).
For a standard Gaussian on \(V\) the probability of all the
strips is at least \(e^{-O_\kappa(\dim V)}\). Indeed, after
conditioning on previous strips, the marginal along the next
normal is a Gaussian times an even log-concave function, by
Pr\'ekopa's marginal theorem. This function decreases with
absolute value, so the conditional strip probability is at least
its unconditional probability. A coordinate of variance
\(\sigma^2\le1\) costs at most \(C_{a'}\sigma^2\) in negative
log probability by the Gaussian tail bound and continuity.
The variances sum to at most \(\dim V\).

Decrease the Gaussian standard deviation to a fixed positive
constant so that the probability outside the smaller ball is
at most half the preceding lower bound. This is possible by
exponential Markov on the squared length, and only increases
the strip probability. The resulting intersection has volume
at least \(e^{-O_\kappa(b)}\) by the Gaussian density bound.
Pack disjoint translates centred in the large ball. Their union
has volume at most \(e^{O_\kappa(b)}\) by Gaussian integration
in the enlarged ball. A maximal packing gives the required
cover by the doubled pieces. In dimension zero take a singleton.

Subtract an occupied point in each piece meeting \(V\cap\mathcal D\).
The translated points lie over restrictions in \(Z\), with
multiplicity at most \(Te^{\pi C_0 b}\) as before. Thus the
integral in the numerator is at most \(Te^{O_\kappa(b)}/n\).
The denominator estimate proves the peak bound.

Some translate of \(q\) puts mass at least \(Q_A(q)\) on \(A\).
Its collision is at most its peak, and Poisson bounds its
dual heat increment by \((\dim V)\log(2)/2\).
Theorem~\ref{mixed} and Section 6 give the asserted cover,
completing the proof of Theorem~\ref{blocks}.

\section{When the Gaussian must have almost full rank}
Return now to the interval factors of Theorem~\ref{mixed}.
Even arbitrarily many such factors cannot in general replace a
fixed positive proportion of the Gaussian directions. The geometric
input below comes from the lattice examples of Lovett and Regev
\cite{LR}.

\begin{theorem}\label{need}
For arbitrarily large \(d\) there is a prime \(p\) and a proper ellipsoid progression \(A\subseteq\F_p^d\), proper also on its double, such that \(\log K\asymp d\) and the following holds. Consider any translated law of Theorem~\ref{mixed}, allowing arbitrary digit widths and Haar noise. Write \(k\) for the dimension over \(\F_p\) of the image of its Gaussian lattice. If the mass \(\alpha>0\) on \(A\), collision \(c\) and increment \(J\) satisfy
\[
              \log(nc/\alpha^4)+J\le C d ,
\]
then \(k\ge d-O_C(d/\log\log d)\). A law with \(k=d\) satisfies this bound on cost for an absolute \(C\).
\end{theorem}
\begin{proof}
Put \(s=\exp(\sqrt{\log d})\), \(R=s\sqrt{d\log\log d}\) and \(w=R/\sqrt d\). Choose a unimodular lattice \(L\) such that every rank-\(j\) sublattice of either \(L\) or \(L^*\) has determinant root at least \(c_0d^{(1-j/d)/2}\). This follows from \cite[Theorem 3.1]{LR} and dual invariance of Haar measure. Put \(A_0=L\cap B_2(R)\). Averaging a translated half-ball and subtracting one contact gives \(n=|A_0|\ge w^d e^{-O(d)}\). Conversely
\[
 n\le e^{\pi d}w^d\rho_{1/w}(L^*)\le w^d e^{O(d)}
\]
by Poisson summation and the weakly stable heat bound applied to \(L^*/c_0\).

Set \(h=\lfloor(1-4/\sqrt{\log d})d\rfloor\). Every affine slice of dimension at most \(h\) meets \(A_0\) in at most
\[
 M=\exp\big(O(1+(R\log d/s^2)^2)\big)=\exp(o(d))
\]
points. Indeed subtract a contact and work in the span of the differences. Every sublattice in that span has determinant root at least \(c_0s^2\). Apply \cite[Theorem 3.2]{LR} at radius \(2R\), using spacing in dimension one. In particular \(\log K\gg d\), since otherwise along a subsequence weak Freiman dimension \cite{GMT,GGMT} in a lattice basis would yield a slice of dimension \(o(d)\) containing \(ne^{-o(d)}\) points. The upper bound \(K\le5^d\) follows by packing.

Choose \(p>\exp(d^3)\) large enough for injectivity on the doubled ball and larger than the absolute values of all nonzero minors of all lists of differences of members of \(A_0\) in a lattice basis. Let \(A\) be its image in \(L/pL\). The rank of every such list survives reduction. Hence the same slice bound holds on every affine subspace of dimension at most \(h\) in the finite group.

Write \(b=d+\log(nc/\alpha^4)+J=O_C(d)\). Since \(nc\ge\alpha^2\), we have \(\alpha\ge e^{-b/2}\). Any nontrivial Haar factor gives \(\alpha\le n/p\), impossible. Use the proof of Theorem~\ref{mixed} with error \(\alpha/2\), noting that the self-convolution collision is at least \(\alpha^4/(5^dn)\). In its intermediate quotient the free lattice has dimension \(r=O(b)\). Its digit columns \(v_i=\Pi e_i/q_i\) satisfy
\[
                     \sum_i q_i^2\|v_i\|^2\le r .
\]
Choose one lift per distinct captured contact from actual realizations in the ball of radius \(O(\sqrt b)\), with torsion included. Their set \(T\) has at least \(\alpha^2/(4c)\ge ne^{-O(b)}\) members. Every translate of a fixed enlargement of that ball has at most \(ne^{O(b)}\) sites by the same shifted Poisson count. In particular the torsion order is below \(p\), so evaluation kills torsion. The free projected lattice maps to the finite group. The dimension of the image of any column list is at most its real rank, by expressing the columns in a lattice basis before reduction.

Take any independent list of at most \(h\) digit columns. Use independent uniform shift coefficients in \(\{0,\ldots,\lfloor1/\|v_i\|\rfloor-1\}\). The shifts are distinct, and their centred second moment is at most \(h/12\). At least half lie in a translate of a radius \(\sqrt d\) ball. Adding these shifts to \(T\) gives at most \(ne^{O(b)}\) sites with multiplicity at most \(M\). Indeed at any one sum all possible physical contacts lie in a single affine slice, and a contact determines the chosen lift and hence the shift. Counting pairs therefore gives \(|T|\prod_i\lfloor1/\|v_i\|\rfloor\le2Mne^{O(b)}\) on this list. Since \(\|v_i\|\le1/2\) and \(\log M=o(d)\), it follows that
\[
                  \sum_{\rm list}\log(1/\|v_i\|)\le C_1 b .
\]

If \(k<h\) put \(t=h-k\) and \(\tau=\exp(-2C_1b/t)\). Columns shorter than \(\tau\) span fewer than \(t\) free dimensions. Their images together with the Gaussian image thus have dimension at most \(h\). The other digits satisfy \(\sum q_i^2\le O(b)\tau^{-2}\) by the trace bound on the columns. Fixing those digits confines the original support to one such slice. Using \(\sum_{\rm other}\log q_i\le\sum_{\rm other} q_i^2\) and the lower bound on \(|T|\) gives
\[
 d\log s-O(d)\le\log n\le\log M+O(b)e^{4C_1 b/t}.
\]
Taking logarithms yields \(t=O_C(d/\log\log d)\). For \(k\ge h\) the claimed estimate is immediate.

Finally use the discrete Gaussian on \(L/w\), returning by multiplication by \(w\) and reduction. Its normalizer is \(w^d\rho_{1/w}(L^*)\), between \(w^d\) and \(w^d e^{O(d)}\). Each original representative has weight at least \(e^{-\pi d}\), so \(\alpha\ge e^{-O(d)}\). The peak after reduction is at most \(e^{O(d)}/w^d\) by shifted maximality on \(pL/w\) and weak stability after scaling. This bounds the collision. The heat increment is at most \(d(\log 2)/2\), completing the proof.
\end{proof}

\section{Binary digits with changing linear constraints}\label{sec:changing}

A different application of collision entropy concerns a box whose binary digits satisfy linear constraints. Even one coordinate can change its partners at every level. We first specify the class of sets and then give a proof by counting actual carries.

In \(G=(\Z/2^h\Z)^I\), with \(I\) finite, let
\[
 P=\left\{\sum_{s=0}^{h-1}2^s x_s:x_s\in a_s+W_s\right\},
 \qquad W_s\le\F_2^I,\qquad k_s=\dim W_s .
\]
Use the representatives zero and one in each physical coordinate. The digit choices are independent in \(P\), of size \(N=2^{\sum k_s}\). We allow products of these sets on disjoint coordinates, with different heights. In a product \(N\) denotes the total cardinality. A partition code consists of words constant on each of a collection of disjoint nonempty blocks and zero elsewhere, with one unrestricted bit per block. Offsets can complement any of the active bits or prescribe any of the inactive ones.

\begin{theorem}\label{moving}
Let \(\varnothing\ne A\subseteq P\), \(n=|A|\), \(\delta=n/N\), \(K=|A+A|/n\), and put
\[
             D=1+\log K+3\log(1/\delta).
\]
For partition codes, with arbitrary changes of blocks and offsets, put \(L=D\). For general codes put
\[
 L=D+\sum_{\text{factors of height }h\ge2}(k_{h-2}-k_0)_+ .
\]
There is a \(2\)-proper symmetric convex coset progression of rank \(O(L)\) with at most \(n\) doubled parameters, a translate of which contains at least \(ne^{-O(L)}\) points of \(A\). At most \(e^{O(L)}\) translates of the same progression cover \(A\).

More generally, for any fixed \(b\ge1\) one may replace the sum by the sum of \((k_{h-b-1}-k_0)_+\) over \(h>b\), with constants depending on \(b\).
\end{theorem}

In particular the bounds are polynomial in \(2K/\delta\) for layers of constant dimension even when their linear subspaces change. The final \(b\) layers may be arbitrary. The density is charged once for the whole subset. No assumption of independence is made on \(A\).

\subsection{The cost of a carry}
For four independent uniform points of \(P\), let \(p\) denote the probability of equality of their two pair sums. Conditioning on all four points falling in \(A\) and applying Cauchy--Schwarz gives
\[
                 Np\ge\delta^3/K .
\]
For each pair of successive levels in one factor set
\[
 \beta_s=\Prob_{x,y\ {\rm uniform\ independent\ in}\ W_s}
                      (xy\in W_{s+1}),
\]
where multiplication is coordinatewise. We claim
\begin{equation}\label{charge}
                  Np\le\prod_{\rm factors}\prod_{s<h-1}\beta_s .
\end{equation}
In one layer write the two inputs of the first sum as \(a_s+x,a_s+x+w\) over \(\F_2\), with \(x,w\) independent uniform in \(W_s\). Given the two incoming carries, agreement of output bits forces the second pair's xor. Its probability is either zero for every \(w\), or \(1/|W_s|\) for every \(w\), according as the incoming discrepancy lies outside or inside \(W_s\).

For another match to be possible the outgoing discrepancy must belong to \(W_{s+1}\). With \(w\) and the other orientation fixed, the first outgoing carry has variable part \(x(1+w)\). Indeed unequal bits pass the incoming carry through, while equal bits produce their common value. Modulo \(W_{s+1}\) the chance of any specified value is bounded by the kernel fraction of this linear map. Averaging over \(w\) gives \(\beta_s\), since \(x(1+w)=x(x+w)\). This conditional bound is uniform in all previous choices. Multiply it together with the xor costs, omitting the outgoing condition at the top. Products of factors give \eqref{charge}.

\subsection{Changing partitions}
Put \(D_0=-\log(Np)\). At a transition make a graph on the old active blocks, with a special vertex \(0\) for inactive positions. Join sources meeting a common new active block. Join an old block to \(0\) also if it meets a new inactive position. For \(xy\) as in \eqref{charge}, the old block values are independent Bernoulli variables of parameter \(1/4\). They must agree on each component, with value zero in the component of \(0\). A component of \(j\) active blocks away from zero contributes
\[
                  (3/4)^j+(1/4)^j\le(3/4)^{j-1}
\]
to \(\beta_s\), and the zero component contributes \((3/4)^j\). End the current word after every active block in the zero component or in a nonsingleton component. Call each such ending a cut. By \eqref{charge} the number of cuts is at most \(2D_0/\log(4/3)\). An uncut parent is partitioned by its children, and each such child meets only that parent.

There is a further obstruction from complementation. In the remaining refinement trees mark a block at \(s\) if it has a two-edge path to a block at \(s+2\) containing coordinates \(i,j\) with
\[
              a_{i,s}+a_{j,s}\ne a_{i,s+1}+a_{j,s+1}
                    \quad\text{in }\F_2 .
\]
Use paths before imposing any of these new cuts. For the \(q_s\) marked blocks at this level, choose one witnessing pair each. Their paths have distinct variables at all three levels. In the three-bit window the projection onto the pairs is therefore uniform on a product of graphs of the form
\[
               x\longmapsto x\mathbin{\mathrm{xor}}m
                      \qquad (x\in\Z/8\Z)
\]
where the two low bits of \(m\) differ. Each graph has collision probability \(3/32\). In fact with \(\sigma_i=(-1)^{m_i}\) the value is \(m+\sigma_1 x+(\sigma_0-\sigma_1)(x\bmod2)\) modulo eight. Given equal reference sums, odd sums force both parity totals to be one. For even sums the two totals are independently uniform on \(\{0,2\}\) and different totals change the other sum by four.

A window of cardinality \(M\) consequently has collision probability at most \(M^{-1}(3/4)^{q_s}\). Given compatible projected vertices and the first three full vertices, at most one fourth vertex works, with conditional probability at most \(8^{q_s}/M\). Incoming carries translate one sum law relative to the other, so Cauchy--Schwarz gives the same upper bound. Expose disjoint three-bit windows starting in any one residue class modulo three, using the elementary reciprocal-size bound on uncovered intervals. Multiplying and taking logarithms in each class gives \(\sum q_s\le3D_0/\log(4/3)\), summed also over factors. Cutting after the marked blocks brings the total number \(c\) of cuts to at most \(5D_0/\log(4/3)\).

\subsection{A lattice with one coordinate per cut}
Start a tree at every active block without an uncut predecessor. In a tree starting at level \(a\), a coordinate \(i\) of the root ends at a cut or the physical top, say just before level \(t_i\). Read its word in \(\Z/2^{t_i-a}\Z\). These word vectors form a coset of a subgroup \(H_v\) for the tree \(v\). Indeed, two coordinates sharing \(l\) initial nodes have low \(l\)-bit words differing by xor with a mask constant except possibly at the top bit. A change earlier would have caused a cut. Such an xor is affine with slope \(1\) or \(-1\) modulo \(2^l\), by complementing the entire word and possibly flipping the top bit. These pairwise affine congruences suffice, since undoing the masks gives one common bit at every node. The coset has size two to the number of nodes. Thus \(H_*=\prod_v H_v\) has order \(N\).

For each cut \(j\) choose a reference axis of its terminal block. Let \(m_j=2^{t-a}\) be its word modulus and \(\ell_j\) the reference projection on \(H_*\). Form the group
\[
 \mathcal L=\{(g,z)\in H_*\times\Z^c:
                      z_j\bmod m_j=\ell_j(g)\text{ for all }j\}.
\]
It splits as a finite group times a rank \(c\) lattice by lifting a basis of its projection to \(\Z^c\), which contains \(\bigoplus_jm_j\Z\).

Partition every reference interval into sixteen equal consecutive bins, or singletons for smaller moduli. A largest joint cell retains at least \(16^{-c}n\) vertices. Within it, ordinary integer differences at every axis of a cut block equal a fixed sign times the reference difference. Flipping the top bit amounts to adding a constant on each half interval. For a singleton use a sign from the modular congruence. Define a homomorphism on \(\mathcal L\) by adding in each physical axis the following contributions of its successive active segments. A segment reaching the top contributes \(2^a\) times its component coordinate in \(g\). A segment ending at cut \(j\) contributes \(2^a z_j\) with the indicated sign. Inactive digits cancel. All differences from a cell anchor occur with \(|z_j|\le m_j/16\).

A kernel element with \(|z_j|<m_j\) is zero. In order of increasing start level, subtract the already vanishing earlier contributions on each axis, divide by \(2^a\) and reduce modulo \(2^{t_i-a}\). Later segments vanish in this reduction. The result is the actual modular group coordinate, also at a cut by the congruence defining \(\mathcal L\). Hence the component vanishes, and at its cuts \(m_j\mid z_j\) forces \(z_j=0\). This proves injectivity on the doubled box. There are at most \(N\) doubled parameters since every \(g\) admits at most one lift there.

Use the size adjustment of Section 6 with target \(n\), since \(N/n=1/\delta\) and \(c=O(D)\). The resulting translate still captures \(ne^{-O(D)}\) points. Maximal disjoint translates of the captured set by elements of \(A\), followed by packing the doubled body, give the cover as in Section 6. This proves the partition assertion.

\section{Schur squares and the last layers}

\begin{lemma}\label{schur}
Let \(U\le\F_2^I\) have dimension \(k\) and put \(e=\dim\langle xy:x,y\in U\rangle-k\). In any systematic basis the coordinate functionals of weight at least two span a space of dimension at most \(4e/3\). The factor is sharp.
\end{lemma}
\begin{proof}
A systematic basis means that some \(k\) coordinate rows are the unit vectors. For a row \(v\) put \(p(v)=(v_i v_j)_{i<j}\). The matrix of these profiles has rank \(e\), since its columns are the off-diagonal basis products vanishing on the systematic positions and the diagonal products are the basis itself.

Choose independent nonsimple rows \(u_1,\ldots,u_l\) spanning all rows of weight at least two. A subset \(S\) gives a dependence of profiles precisely when \(D_S=\sum_{i\in S}u_i u_i^t\) is diagonal. This diagonal matrix is a projection onto the span of those columns, since their column matrix has surjective transpose. Acting on that matrix shows that the columns are orthonormal. Two such projections have product the coordinate projection onto the intersection, spanned by the common columns by independence. Their common columns are orthonormal, so this product equals the sum of the corresponding outer products. Thus the dependence sets are closed under intersection and symmetric difference. Their minimal nonempty members are disjoint and generate the kernel.

Each minimal member has size at least four. A support of size at most three cannot have an orthonormal basis of nonsimple vectors, as the only possible odd weight is three. Thus the kernel dimension is at most \(l/4\) and \(e\ge3l/4\). For equality append to the four unit rows the four weight-three rows of length four. They are orthonormal and their profiles have exactly one dependence. Disjoint copies preserve the ratio.
\end{proof}

The stabilizer bound of Mirandola and Z\'emor
\cite[Theorem 3.3]{MZ} gives a second proof after a small-dimensional
calculation. It also distinguishes the extremal components from
the rest of the code.

\begin{prop}\label{fourblocks}
Discard zero coordinates and decompose the Schur square into
the components of its stabilizer. Call a component special if
its rows in the given systematic coordinates are the four units
on a set of four indices and the four triples on those indices,
with arbitrary positive multiplicities. If there are \(b\) special
components and the nonsimple rows have rank \(l\), then
\[
  4b\le l\le 4b+\tfrac65(e-3b).
\]
In particular, at equality in Lemma~\ref{schur} only special
components and repetitions of single units occur. The constant
\(6/5\) for the other components is sharp.
\end{prop}
\begin{proof}
Write \(W=\langle UU\rangle\). Its stabilizer
\(\{a:aW\subseteq W\}\) is a unital binary algebra. Its elements
are indicators of a Boolean algebra of sets, so the atoms partition
the coordinates, and \(W\) is the direct sum of its restrictions.
Each restriction has trivial stabilizer since a further projector
would extend by zero. On an atom write \(d\) for the rank of the
rows of \(U\), \(t\) for the number of chosen systematic positions,
\(w\) for the dimension of the restricted square, and \(j\) for
the rank of the nonsimple rows there. Restricting commutes with
taking the square. The product bound gives \(w\ge2d-1\).
Thus the contributions \(w-t\) to \(e\) sum exactly, and
\(w-t\ge d\ge j\) unless \(t=d\) and \(w=2d-1\).

In this last case all rows use only those \(d\) systematic
indices. If \(j<d\), then \(j\le w-t\), and for \(d\ge6\)
we always have \(j\le6(w-t)/5\). Otherwise \(j=d\le5\).
The \(d\) independent nonsimple rows have dependent profiles
because their profile rank is at most \(d-1\). The preceding
proof gives an orthonormal family on a coordinate set of size
four or five. Size five is impossible. A row of weight five
cannot be orthogonal to any odd row, and five triples with
pairwise even intersections would give five pairwise intersecting
complementary pairs on five points. Such a family is a star or
is contained in a triangle, so has size at most four.

There are therefore four triples on a common four-set.
Their profiles span the three-dimensional space of even-degree
graphs on that set. For \(d=5\), an independent fifth row uses
the last index and at least one other. The four-dimensional
profile space is then generated by the triangle profiles and
this one extra profile. Any row using the last index and another
has the same edges at the last index, hence is the same row.
All rows avoiding it are units or triples, since a clique of
positive order with even degrees has odd order. In the square,
the off-diagonal product for any edge at the last index therefore
isolates the indicator of the copies of the fifth row.
This indicator stabilizes the square, since square words are
constant on these copies. It is a nontrivial projector, a
contradiction. For \(d=4\) the same even-degree condition leaves
exactly the special component.

Special components have \(w-t=3\) and disjoint systematic
indices. Summing and using rank subadditivity proves the bounds.
If \(l=4e/3\), then \(e=3b\), and on each remaining atom
\(w=t\) forces \(d=t=1\). For sharpness take the six units
and the six rows of weight five in length six. The latter are
orthonormal and an edge \(ij\) tests the sum of all coefficients
except \(i,j\) in a profile dependence. Hence all coefficients
are equal, \(e=5\) and \(l=6\). No triple occurs.
\end{proof}

The decomposition here is for the square. For example, take five
units, the four triples on the first four indices and the row
\(e_1+e_5\). In the original code this last row connects the
fifth index to the first four. In the square its copies are
isolated by the product of columns one and five, so the four
triples still belong to a special component. Here
\((l,e,b)=(5,4,1)\).

\subsection{Reduction to partition codes}
First allow a charge \(\sum_{h\ge2}(k_{h-1}-k_0)_+\) in place of the sum in Theorem~\ref{moving}. Height-one factors are affine subgroups. An arbitrary binary basis there gives an injective homomorphism from a product of one-bit axes onto the difference subgroup, so we may use the partition argument in those coordinates.

For \(s<h-1\) put \(d_s=-\log_2\beta_s\). This is the analytic rank of the trilinear form \(\langle xy,z\rangle\) with \(x,y\in W_s\), \(z\in(\F_2^I/W_{s+1})^*\). By Lampert \cite[Theorem 1.2]{Lampert} the slice rank is \(O(d_s)\). A nonzero form has \(d_s\ge\log_2(4/3)\), by testing one nonzero scalar bilinear form, so the additive constant is harmless. Intersect the input linear kernels from the slices in the two input slots and span the output vectors in the remaining slices. This gives \(U_s\le W_s\) of codimension \(c_s\) whose products modulo \(W_{s+1}\) span dimension \(l_s\), where \(c_s+l_s=O(d_s)\). Since \(x^2=x\),
\[
 e_s=\dim\langle U_s U_s\rangle-\dim U_s
       \le k_{s+1}-k_s+c_s+l_s,\qquad
 \dim W_s-\dim(W_s\cap W_{s+1})\le c_s+l_s.
\]
Write \(\Delta(U,V)=\dim U+\dim V-2\dim(U\cap V)\). This satisfies the triangle inequality by intersecting inside the middle space. Zero out all nonsimple rows of \(U_s\) to obtain a partition code \(V_s\). The systematic rows survive, and the common kernel of the changed functionals gives identical words. Hence
\[
 \Delta(W_s,V_s)\le c_s+8e_s/3 .
\]
Use \(V_{h-1}=V_{h-2}\). The extra distance is at most the preceding distance plus \(k_{h-1}-k_{h-2}+2(c_{h-2}+l_{h-2})\). All downward jumps together cost \(O(\sum d_s)\), so all upward jumps together cost at most the positive endpoint growth plus this error. Summing the excess bounds telescopes. By \eqref{charge}, the total distance is \(O(D+\sum_{h\ge2}(k_{h-1}-k_0)_+)\).

Sort the original points by their joint digit cosets modulo \(V_s\). The number of classes is at most two to the total distance. A largest one lies in a partition parent of size at most \(N\) times the same factor. Its inverse density and doubling thus have logarithms bounded by a constant times the stated cost. Apply the partition case of Section~\ref{sec:changing} to this class and pack in the original sumset. This proves the provisional bound.

\subsection{Lifting through a bounded-exponent kernel}
We give a set-theoretic lifting argument so that the last layers need no subgroup assumption.

\begin{lemma}\label{kerlift}
Let \(f:G\to G'\) be a surjection of finite abelian groups with \(m\ker f=0\) for a fixed positive integer \(m\). Let \(B\subseteq G\) be nonempty with doubling \(K_B\). Suppose \(f(B)\) lies in a translate of a \(2\)-proper convex coset progression \(H+\phi(C\cap\Lambda)\) of rank \(d\) and count \(V\). For \(N'=|f(B)|\) put \(M=2^d(2K_B)V/N'\). There is a \(2\)-proper progression in \(G\) of rank at most \(d\), count at most \(M^{O_m(1)}|B|\), containing in one translate at least \(M^{-O_m(1)}|B|\) points of \(B\).
\end{lemma}
\begin{proof}
Remove the translate by lifting it. Write \(\widehat H=f^{-1}(H)\), choose a homomorphic lift \(\psi\) of \(\phi\) on a lattice basis and work in \(E=\widehat H\oplus\Lambda\) with evaluation \((u,x)\mapsto u+\psi(x)\). Write \(S=C\cap\Lambda\). Each point of \(B\) has a unique lift in \(\widehat H\times S\), giving a set \(X\). Evaluation is injective even on \(\widehat H\times(2C\cap\Lambda)\), since applying \(f\) recovers the lattice coordinate and then subtraction recovers \(u\). Thus \(|X+X|=K_B|X|\).

Project \(X\) to \(H\oplus\Lambda\) by \(F(u,x)=(f(u),x)\). Its image has size \(N'\). Maximal disjoint translates of \(F(X)\) centred in \(H\times S\) number at most \(5^d V/N'\), by packing the doubled body. Hence these centres plus \(F(X)-F(X)\) cover \(H\times S\). The rule \(F(e)\mapsto me\) is a homomorphism, since \(m\ker F=0\). Consequently
\[
 Z=(m\widehat H)\times\{mx:x\in S\}
\]
is covered by that many translates of the dilation of \(X-X\) by \(m\). Thus by Pl\"unnecke--Ruzsa
\[
                |2X+Z|\le 5^d(V/N')K_B^{2+2m}|X|.
\]
Here \(2X=X+X\).

Project \(E\) onto \(Q=\widehat H/m\widehat H\), forgetting the lattice coordinate, and denote the image of \(X\) by \(Y\). Since \(Z\) projects to zero, \(|2Y||Z|\le|2X+Z|\). Conversely a fibre of \(X\) over \(Y\) has size at most \(|m\widehat H||S|=|Z|\). It follows that \(Y\) has doubling \(M^{O_m(1)}\) and \(|Y||Z|\le M^{O_m(1)}|X|\). Use bounded-exponent PFR \cite[Theorem 1.1]{BT} in \(Q\) to cover \(Y\) by \(M^{O_m(1)}\) cosets of a subgroup \(T\) of order at most \(|Y|\), with the trivial case immediate. Choose the coset containing the most points of \(X\) under projection. Its inverse image in \(\widehat H\) is a translate of a subgroup of order \(|T||m\widehat H|\). Use that subgroup with the same lattice body and evaluation. Its count is \(|T||Z|\), and double properness follows from injectivity above.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{moving}]
In each factor forget the last \(\min(b,h)\) layers by reduction, allowing a trivial quotient. This gives a surjection with kernel killed by \(2^b\). Write \(P_0\) for the prefix parent and \(F_0=N/|P_0|\) for the common fibre size of the full parent. Retain the fibres of \(A\) of size at least \(\delta F_0/2\), losing at most \(n/2\) points. Their prefix set \(Y\) has
\[
 |Y|\ge n/(2F_0),\qquad |Y+Y|\le2Kn/(\delta F_0).
\]
Indeed each occupied quotient sum has at least that threshold of distinct actual sums. Thus the inverse density is at most \(2/\delta\) and doubling at most \(4K/\delta\). Apply the provisional result to \(Y\), with the endpoint cost now taken at the last retained layer of each factor. Denote the resulting cost by \(O(L)\), using the sum specified for \(b\). Select all retained vertices over the captured prefix points as \(B\). Then \(|B|\ge ne^{-O(L)}\), \(K_B\le e^{O(L)}\) and the quotient progression has count at most \(|Y|\le e^{O(L)}|f(B)|\). Lemma~\ref{kerlift} and the size adjustment of Section 6 give the required count and capture, followed by the same covering argument. Taking \(b=1\) proves the stated endpoint saving.
\end{proof}

If instead the omitted parent is a coset of a subgroup \(H_0\) of the reduction kernel \(J\), one may omit arbitrarily many layers provided \(J/H_0\) has bounded exponent. In \(G/H_0\) there is one parent point per prefix. Apply Lemma~\ref{kerlift} there to the selected points above the captured prefixes, using the same doubling bound as for the retained coset labels, since distinct sums of those labels each have at least \(\delta|H_0|/2\) physical sums. Pull back the finite period to its full preimage and lift the free generators. The count multiplies by \(|H_0|\) and each captured point restores at least \(\delta|H_0|/2\) vertices. Double properness follows first in the quotient and then in its period. Adjust size as before. In contrast, the theorem gives no uniform control of positive dimension growth distributed across an unbounded number of arbitrary earlier layers.

\end{document}